\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.13in,top=1.00in,bottom=1.02in,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A sharp valuation bound for lacunary polynomials on a line},
  pdfauthor={Alexander Whatley}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\title{A sharp valuation bound for lacunary polynomials on a line}
\author{Alexander Whatley}
\date{December 11, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a linear combination of \(m\ge 2\) linearly independent polynomials
\(X^{a_i}(1+X)^{b_i}\) over a field of characteristic zero, with all
coefficients nonzero, we prove that the order of vanishing at zero exceeds
\(\min_i a_i\) by at most \(2m-3\). This answers a question of Chattopadhyay,
Grenet, Koiran, Portier and Strozecki. If exactly \(r\ge 2\) terms attain
the minimum, the sharp bound on the excess is \(2m-r-1\). The proof counts
sign changes during successive divisions by \(Y-1\), where \(Y=1+X\).
It yields a linear gap criterion for detecting linear factors.
\end{abstract}

\section{The valuation question}

Let \(K\) be a field of characteristic zero. For \(0\ne P\in K[X]\), write
\(v(P)=\ord_{X=0}P\), the smallest exponent with nonzero coefficient.
Consider the restriction of a bivariate lacunary polynomial to \(Y=1+X\),
\begin{equation}\label{eq:sum}
 P(X)=\sum_{i=1}^m c_i X^{a_i}(1+X)^{b_i},
 \qquad c_i\in K\setminus\{0\},\quad a_i,b_i\in\mathbb Z_{\ge0}.
\end{equation}
Put \(a=\min_i a_i\) and \(r=\#\{i:a_i=a\}\).

For linearly independent summands, Chattopadhyay, Grenet, Koiran,
Portier and Strozecki obtained \(v(P)\le a+\binom m2\) by a Wronskian
argument. They constructed examples with \(v(P)=a+2m-3\) and asked
for the optimal bound \cite[discussion after Theorem~1 and Proposition~5]{issac}.
See also \cite[Section~2.3 of the preprint]{jsc}. We show that their
examples are extremal.

\begin{theorem}\label{thm:main}
Suppose the polynomials \(X^{a_i}(1+X)^{b_i}\) in \eqref{eq:sum} are
linearly independent over \(K\). For fixed \(a,m,r\), the largest possible
value of \(v(P)-a\) is
\[
 \begin{cases}
 0 &\text{if } r=1,\\
 2m-r-1 &\text{if } 2\le r\le m.
 \end{cases}
\]
Every maximum can be attained with integer coefficients.
In particular, for \(m\ge2\) the maximum over all \(r\) is \(2m-3\).
\end{theorem}

The case \(r=1\) follows by reading the coefficient of \(X^a\).
At the other extreme \(r=m\), the formula gives the classical
\(m-1\) bound for the multiplicity of a nonzero root of a polynomial
with \(m\) terms. In general, the \(r\) terms of minimum exponent
supply at most \(r-1\) sign changes, and each remaining term can add
at most two. We arrange the divisions so that every additional order
of vanishing uses at least one sign change.

\newpage
\section{Proof of the upper bound}

For a real polynomial \(F(Y)\), let \(V(F)\) count the sign changes in its
coefficients in increasing degree, with zero coefficients omitted.
Set \(V(0)=0\). We use two elementary properties of sign variation.
Avenda\~no \cite[Remark~6 and Proposition~7]{av} uses the second
property to count roots on lines. Lebl and Peters
\cite[proof of Lemma~3.3]{lp} compare the numbers of sign changes
in adjacent rows of a Newton diagram to bound degrees.

\begin{lemma}\label{lem:variation}
For \(0\ne F\in\mathbb R[Y]\) one has \(V((Y-1)F)\ge V(F)+1\).
For any \(F,G\in\mathbb R[Y]\), if \(G\) has at most \(h\) nonzero terms,
then \(V(F+G)\le V(F)+2h\).
\end{lemma}

\begin{proof}
Write \(F=\sum_j f_jY^j\), extending the coefficients by zero. The
first nonzero coefficient of \((Y-1)F\) has sign opposite to the first
one of \(F\). Partition the nonzero coefficients of \(F\) into maximal
runs of equal sign. If \(f_j\) ends a run, the coefficient
\(f_j-f_{j+1}\) of \(Y^{j+1}\) in \((Y-1)F\) has that run's sign.
Together the indicated positions exhibit \(V(F)+1\) changes.
For the second assertion, changing a single coefficient can introduce
at most two changes, one on each side of its position. Change the
affected coefficients one at a time.
\end{proof}

\begin{proof}[Proof of the bound in Theorem~\ref{thm:main}]
It suffices to work over \(\mathbb R\). Indeed, apply a \(\mathbb Q\)-linear
functional from the rational span of the \(c_i\) to \(\mathbb Q\) that is
nonzero on each \(c_i\) and on the first nonzero coefficient of \(P\).
Such a functional exists since finitely many proper hyperplanes cannot
cover the dual of this finite-dimensional space over \(\mathbb Q\).
The summand polynomials have integer coefficients, so this operation
preserves \(v(P)\). Their independence is unchanged on passing to
\(\mathbb R\), since their coefficient matrix has integer entries.

Divide out \(X^a\) and relabel the exponents so that \(a=0\). Let
\(N=v(P)\). We may assume \(N>0\), which forces \(r\ge2\).
Write \(Y=1+X\) and define
\[
 C_s(Y)=\sum_{a_i=s}c_iY^{b_i},\qquad n_s=\#\{i:a_i=s\},\qquad
 R_s(Y)=\frac{\sum_{j=0}^s (Y-1)^j C_j(Y)}{(Y-1)^s}
 \quad(0\le s<N).
\]
The full sum \(P(Y-1)\) and the terms omitted from the numerator
are divisible by \((Y-1)^{s+1}\). Thus \(R_s\) is a polynomial
divisible by \(Y-1\). It is nonzero, since its numerator is a nonempty
partial sum of an independent family with nonzero coefficients.

Now \(R_0=C_0\), so \(V(R_0)\le r-1\). For \(0\le s<N-1\),
Lemma~\ref{lem:variation} gives
\[
 R_{s+1}=\frac{R_s}{Y-1}+C_{s+1},\qquad
 V(R_{s+1})\le V(R_s)-1+2n_{s+1}.
\]
Since \(R_{N-1}\ne0\) is still divisible by \(Y-1\), we obtain
\[
 1\le V(R_{N-1})\le r-1-(N-1)+2\sum_{s=1}^{N-1}n_s
 \le r-N+2(m-r).
\]
Rearranging gives \(N\le 2m-r-1\), as required.
\end{proof}

Independence serves only to keep the partial sums nonzero.
Thus the upper bound still holds if every nonempty sum over
\(\{i:a_i\le s\}\) is nonzero. Over an arbitrary field of characteristic
zero, one simply chooses the functional above to preserve a nonzero
coefficient of each of these finitely many distinct partial sums as well.

\newpage
\section{Sharpness with a prescribed number of minimum exponents}

\begin{proof}[Proof of attainment in Theorem~\ref{thm:main}]
A common factor \(X^a\) restores any prescribed minimum. For \(r=1\)
take \(1,X,\ldots,X^{m-1}\) with all coefficients one. Suppose
\(2\le r\le m\) and put
\[
 k=m-r,\qquad n=2k+r-1=2m-r-1.
\]
The polynomials \(S_n(Y)=Y^n+(-1)^n\) satisfy \(S_0=2\), \(S_1=Y-1\)
and \(S_n=(Y-1)S_{n-1}+YS_{n-2}\) for \(n\ge2\).
Consequently for \(n\ge1\) there are positive integers \(d_{n,j}\) with
\(d_{n,0}=1\) such that
\[
 S_n(Y)=\sum_{j=0}^{\lfloor n/2\rfloor}
              d_{n,j}(Y-1)^{n-2j}Y^j .
\]
This follows by induction, since the two terms in the recurrence
supply all the indicated indices with positive coefficients.

Retain the terms through \(j=k\), writing
\[
 C(Y)=\sum_{j=0}^k d_{n,j}(Y-1)^{n-2j}Y^j.
\]
The last term shows that \(C\) has order exactly \(n-2k=r-1\) at
\(Y=1\). Thus \(V(C)\ge r-1\) by Lemma~\ref{lem:variation}, so \(C\)
contains at least \(r\) powers of \(Y\). On the other hand, each
term discarded from \(S_n\) has degrees between \(k+1\) and
\(n-k-1\). Hence the support of \(C\) lies in
\[
 \{0,n\}\ \cup\ \{k+1,\ldots,n-k-1\},
\]
a set of exactly \(r\) integers, with the second set empty if \(r=2\).
All these powers therefore occur. Setting \(Y=1+X\) gives
\begin{equation}\label{eq:attain}
 X^n=C(1+X)-\sum_{j=1}^k d_{n,j}X^{n-2j}(1+X)^j.
\end{equation}
The \(r\) powers of \(1+X\) in \(C(1+X)\) have first exponent zero
and degrees \(0,n\) and \(k+1,\ldots,n-k-1\). The other \(k\)
terms have positive first exponents and degrees \(n-1,\ldots,n-k\).
These degree sets are disjoint. Thus the \(m\) summands have pairwise
distinct degrees and are independent. All coefficients are integers.
\end{proof}

For \(r=2\), \eqref{eq:attain} recovers the extremal family of
\cite[Proposition~5]{issac}. Its odd-degree identity also arises
from the polynomials of D'Angelo, Kos and Riehl
\cite[Section~2]{dkr} on setting their variables equal to \(-X\) and
\(1+X\). Truncating the recurrence allows us to prescribe \(r\).

For example, when \(m=5\) and \(r=3\) we obtain
\[
 X^6=(1+X)^6-2(1+X)^3+1-6X^4(1+X)-9X^2(1+X)^2.
\]
The five degrees are \(6,3,0,5,4\), and precisely three terms
have first exponent zero.

\newpage
\section{A linear gap criterion}

We can now replace \(\binom t2\) in the gap theorem
\cite[Theorem~6]{issac} by \(g(t)=\max\{0,2t-3\}\) for \(t\ge1\).
Order the summands of \eqref{eq:sum} so that \(a_1\le\cdots\le a_m\)
and write \(P_s\) for the sum of the first \(s\) terms.

\begin{corollary}\label{cor:gap}
For any \(s\) such that \(P_s\ne0\),
\[
 v(P_s)\le B_s:=\max_{1\le i\le s}\{a_i+g(s-i+1)\}.
\]
If \(s<m\) and \(a_{s+1}>B_s\), then \(P=0\) if and only if
\(P_s=0\) and \(P-P_s=0\).
\end{corollary}

\begin{proof}
Represent \(P_s\) using a linearly independent subfamily of the first
\(s\) polynomials and discard any zero coefficients. If \(i\) is the
least index used, this representation has at most \(s-i+1\) terms and
minimum exponent \(a_i\). Apply Theorem~\ref{thm:main} and monotonicity
of \(g\). For the second assertion, every term of \(P-P_s\) is divisible
by \(X^{a_{s+1}}\). It cannot cancel the lowest nonzero coefficient
of a nonzero \(P_s\).
\end{proof}

In particular, a cut is valid at the \emph{first} index \(s<m\)
with \(a_{s+1}>a_1+g(s)\). Indeed \(a_i\le a_1+g(i-1)\) for
\(2\le i\le s\), and \(g(u)+g(v)\le g(u+v)\) for positive integers
\(u,v\). Hence \(B_s=a_1+g(s)\).

Equality \(a_{s+1}=B_s\) need not suffice. For \(s\ge2\), take
\eqref{eq:attain} with \(m=s\) and \(r=2\), then append
\(-X^{2s-3}\) to the right side. In increasing order the first
exponents are \(a_1=0\) and \(a_i=g(i-1)\) for \(2\le i\le s+1\).
Thus \(a_{s+1}=B_s=2s-3\). The whole sum vanishes, while its first
\(s\) terms sum to \(X^{2s-3}\).

The criterion applies on any line \(Y=uX+v\) with \(uv\ne0\), since
\(Z=uX/v\) reduces to \eqref{eq:sum} after rescaling coefficients.
In fact, split \(F=\sum_i c_iX^{a_i}Y^{b_i}\) at \(a_{s+1}>B_s\).
For any \(h\ge1\), the factor \((Y-uX-v)^h\) divides \(F\) if and
only if it divides both parts. By Taylor expansion, divisibility
means that each \(\partial_Y^j F\), \(0\le j<h\), vanishes on the line.
The criterion applies to each derivative, since differentiation
leaves the \(X\)-exponents unchanged and deleting terms can only
decrease the bound on a nonzero first part.

\medskip
\noindent\textit{Use of AI.}
OpenAI's ChatGPT generated the sign-variation proof, the construction
for prescribed \(r\), and the manuscript in response to the author's
research questions.

\end{document}